\documentclass[11pt,a4paper]{article}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\pdftrailerid{}\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,microtype}
\usepackage[margin=25mm]{geometry}
\usepackage{booktabs,tikz}
\usetikzlibrary{arrows.meta,calc,positioning}
\usepackage[font=small,labelfont=bf,labelsep=period]{caption}
\usepackage[hidelinks,bookmarksnumbered]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\allowdisplaybreaks[1]
\newcommand{\PaperTitle}{Equality and sharp information bounds for bipartite graph tensor prices}
\hypersetup{pdftitle={\PaperTitle},pdfauthor={YURI ODAGIRI},pdfsubject={Preprint}}
\title{\bfseries\fontsize{16}{20}\selectfont Equality and sharp information bounds for\\bipartite graph tensor prices}
\author{\href{https://orcid.org/0009-0001-2250-1784}{YURI ODAGIRI}}
\date{Preprint \enspace$\cdot$\enspace 31 December 2026}
\newcommand{\Z}{\mathbb Z}
\newcommand{\C}{\mathbb C}
\newcommand{\T}{\mathsf T}
\newcommand{\LL}{\mathsf L}
\newcommand{\lb}{\log_2}
\newcommand{\eps}{\varepsilon}
\begin{document}
\maketitle
\begin{abstract}
Place the two endpoints and the label of a random edge at the
vertices of a unit equilateral triangle. When does half the sum of
their entropies account for the tensor price? For a finite simple
bipartite graph with $M>0$ edges, the maximum entropy score equals
the price exactly when every component containing an edge is complete
bipartite. Otherwise the gap exceeds $1/(12500M^{7/3})$.
These bounds hold for every compatible complex spectral system
on the plane and every ordered triangle of this shape. Such systems
exist. We transfer a price bound for the union of the standard and
Walsh bases to the three-edge path.

For a fixed price $H$ and a finite joint law, the excess of the
asymptotic type price over the entropy score vanishes exactly when
the endpoints are independent given their common part. The best
upper bound by a multiple of the remaining mutual information has
coefficient $\alpha_H$ determined by a limit on three edges. Comparing
even cycles with two-row lists gives $1/4300<\alpha_H\le1/2$.
The same coefficient gives the price loss $(1/2-\alpha_H)\rho+o(\rho)$
for dispersed missing pairs of density $\rho$ at every aspect ratio.
\end{abstract}

\section{When does entropy determine the price?}\label{sec:setup}
Place a finite simple bipartite graph $G$ with nonempty edge set
$E\subseteq I\times J$ at the first two vertices of a unit equilateral
triangle. The third vertex records the edge. Write
\[
 \T_G=\sum_{(i,j)\in E}e_i\otimes e_j\otimes e_{(i,j)}.
\]
For any law $P$ on $E$ let $X,Z$ be the endpoints of a random edge.
The entropy at the third site is the joint entropy $S(X,Z)$. With
natural logarithms, set
\[
 D(P)=\tfrac12\big(S(X)+S(Z)+S(X,Z)\big),
 \qquad D_G=\max_{P}D(P).
\]
How much of the price of $\T_G$ can these three entropies detect?

\paragraph{Prices on the plane.}\label{sec:placement}
At each finite set $S$ of at least two distinct points in the
Euclidean plane take a spectral point $f_S$ on complex tensors and a
scale $c_S>0$. The bit price $c_S\lb f_S$ of a nonzero tensor must
agree for all $S$ containing its sites, grouping the legs at each
point and inserting trivial legs at unused points. A binary index
shared by two points must cost their distance in bits. Such
\emph{compatible systems} exist by \cite[Theorem~1.1]{ATG}.
The formal proof applies the spectral plane theorem of
\cite{OAILean} over $\C$.

Choose any such system and any ordered unit equilateral triangle.
The triangle has scale $3/2$ by \cite[Section~1.3 and Appendix~B]{A}.
Write $f$ for the spectral point there and use $H=\tfrac32\ln f$
on nonzero tensors, with $h=H/\ln 2$ in bits. A single choice
works simultaneously for all graphs and laws below. We keep it
fixed when taking limits.

\begin{theorem}\label{thm:classification}
Every such price satisfies $H(\T_G)\ge D_G$. Equality holds if and
only if every component containing an edge is complete bipartite.
In this case, writing $C$ for the edge sets of these components, put
$s=\sum_C |C|^{2/3}$. Then
\[
 H(\T_G)=D_G=\tfrac32\ln s,\qquad
 P_*(e)=|C|^{-1/3}/s\quad(e\in C)
\]
gives the maximizing law. In every other case,
$H(\T_G)-D_G>1/(12500\,|E|^{7/3})$.
\end{theorem}

For the quantum functional with equal singleton weights,
\cite[Theorem~4.20]{CVZ} gives the corresponding entropy
formula on free supports. Here distinct edges
differ in their edge label and in at least one endpoint. Our question
concerns all prices with the stated planar extension. The source
of strictness will be a comparison across configurations of points.

An incomplete component contains three edges of a rectangle with
the fourth missing. This observation reduces the strict inequality
to finding one graph with a gap and encoding its edges in a power of
the path. Sections~\ref{sec:circulant}--\ref{sec:classification}
give this argument with an unspecified positive bound for each
graph. Section~\ref{sec:numbers} gives the stated bound by a
second construction that needs only a cycle.

\paragraph{Before maximizing.}
For a rational joint law $P$, take all pairs of words of length $N$
with joint frequencies $P$, using multiples of a common denominator.
Regard them as edges between the two marginal type classes.
Their graph price per letter tends to $F(P)$, the type price.
This function extends continuously to all finite laws
(Theorem~\ref{thm:continuous}). Put $\Delta(P)=F(P)-D(P)$.
Let $C$ index the connected components of the bipartite support
of $P$, after deleting null letters. Both endpoints determine $C$.
In Sections~\ref{sec:alpha}--\ref{sec:individual} we prove
\[
 \Delta(P)=0\ \Longleftrightarrow\ X\perp Z\mid C,\qquad
 0\le\Delta(P)\le\alpha_H\big(I(X;Z)-S(C)\big).
\]
Here $I$ is mutual information. The coefficient is optimal for each
fixed price even on two binary alphabets. It is the limit of
$\Delta/I$ on a three-edge path with successive masses $u,1-2u,u$
as $u$ decreases to zero. We obtain $1/4300<\alpha_H\le 1/2$.
Whether the upper bound is strict remains open.

\paragraph{Missing pairs.}
The same coefficient determines the first-order loss in a nearly
complete graph. Suppose a fraction $\rho>0$ of the pairs is missing.
Compute the mean square of the missing fractions over rows and
again over columns. Let $\sigma$ be the sum of these two means
divided by $\rho$. At every aspect ratio, Theorem~\ref{thm:near} gives
\[
 \sigma\to0\quad\Longrightarrow\quad
 \ln(|I||J|)-H(\T_G)=(1/2-\alpha_H)\rho+o(\rho).
\]
If $\alpha_H<1/2$ and $\rho\to0$, the converse holds as well.

\subsection{A graph chosen before the price}\label{sec:circulant}
For positive integers $m,q$ write $C_m=\Z/m\Z$. Take distinct shifts
$s_0,\ldots,s_{q-1}\in C_m$ and use the doubling map
$s\mapsto 2s$ from $C_m$ to $C_{2m}$. Each shift gives one perfect
matching. The graph and its tensor are
\[
 G_s=\{(x,x+2s_j): x\in C_{2m},\ 0\le j<q\},\qquad
 \T_s=\sum_{x,j} e_x\otimes e_{x+2s_j}\otimes e_{(x,j)}.
\]
\begin{theorem}\label{thm:gap}
Fix an integer $k\ge1000$ and put $q=2^k$. There is an integer $n\ge1$
such that, with $b=2n+1$, $m=b^q-1$ and $s_j=b^j\bmod m$,
the graph $G_s$ is simple and edge-transitive, and every price $H$
in Theorem~\ref{thm:classification} satisfies
\[
  H(\T_s)>\max_P D(P)+\tfrac12\ln 2
  =\tfrac32\ln(2m)+\tfrac{k+1}{2}\ln 2.
\]
The uniform edge law attains the maximum.
\end{theorem}

We use bits through Section~\ref{sec:interpolate} to recover a
high-price list from $\T_s$.
For a matrix $X$ with columns $X_i$, set
$\LL(X)=\sum_i e_i\otimes e_i\otimes X_i$ and write $h(X)$ for
$h(\LL(X))$. Figure~\ref{fig:route} shows where the price is spent.
The size of the graph can grow rapidly with $k$. The purpose of the
construction is to make the choice of graph uniform over prices.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[font=\small,>=Stealth,
  box/.style={draw,rounded corners=1.5pt,inner sep=5pt}]
\node[box] (g) at (0,0) {$\T_s\otimes E_m$};
\node[box] (d) at (5,0) {$\LL(Z)^{\oplus m}$};
\node[box] (a) at (10.4,0) {$\LL(Z_a)$ for each $a$};
\node[box] (x) at (10.4,-1.7) {$\LL(X)^{\otimes n}$};
\draw[->] (g) -- node[above]{Fourier maps} node[below]{minimum slice} (d);
\draw[->,dashed] (d) -- node[above]{translate selections} node[below]{price comparison} (a);
\draw[->] (a) -- node[right,align=left]{sum weighted\\$n$th powers} (x);
\node[align=left,anchor=west] at (-.6,-1.6)
  {$E_m$ shares $m$ labels between the two ends.\\
   $Z_a$ selects columns with repetitions.};
\end{tikzpicture}
\caption{The first arrow uses a minimum weight slice. The dashed
arrow compares prices using all translates $a+b$ of the selected column
indices, each undone by row scalings. Under the injectivity condition
of Proposition~\ref{prop:transfer}, the downward arrow expresses
$\LL(X)^{\otimes n}$ as a linear combination of the powers
$\LL(Z_a)^{\otimes n}$ over all selections $a$.}\label{fig:route}
\end{figure}

\section{The four input directions}\label{sec:four}
\paragraph{One evaluation in three orders.}\label{sec:rules}
We use the local rules of \cite[Section~1.1]{A} with wire exponent
$2/3$. The value $f$ is monotone under independent linear maps,
multiplicative on tensor products and additive on direct sums, with
$f(0)=0$. We list the sites in the orders
\[
 (X,Z,\text{edge}),\qquad (X,\text{edge},Z),\qquad (Z,\text{edge},X).
\]
In the last two orders we evaluate $U$ and $V$ by applying the
original $f$ to $(U_{i,e,j})_{i,j,e}$ and $(V_{j,e,i})_{i,j,e}$,
respectively. This just reorders the local maps and the blocks in
sums and products. In each order a wire sharing an index of size
$r\ge1$ between the first two sites has length one and hence value
$r^{2/3}$ by \cite[Section~1.3]{A}. For $r=0$ the wire is zero.
Thus each pair can serve as the two readers of a label.
For $r\ge1$ the bit cost is $\lb r$ for a pair and $\tfrac32\lb r$
for all three.

We use two consequences of the local rules. An ordinary sum of $r$
tensors has price at most the largest summand price plus
$\tfrac32\lb r$, by folding the three factors of a direct sum. A label
of size~$r$ readable separately at each of the first two sites can be
copied to the third at cost at most $\tfrac12\lb r$
\cite[Lemma~3.4]{A}. The latter estimate is the two-reader case of
\cite[Proposition~5.2]{Euclid}. See also \cite[Corollary~4.1]{ATG}.

\begin{lemma}\label{lem:cover}
Let $X,Y$ be nonzero lists and $B,W$ positive integers. In each of $B$ blocks select as many columns
of $X$ as there are columns of $Y$, with repetitions allowed. Suppose
each input column is used at most $W$ times in total. Within each
block suppose a single linear map and individual column scalings
give the ordered list $Y$. Then
\[
 h(Y)+\lb B\le h(X)+\lb W .
\]
\end{lemma}
\begin{proof}
Adjoin a wire with $W$ labels between the first two factors.
Use a distinct copy for each occurrence of a given input column.
The first two sites can now select and reorder the columns and each
can read the block number. Copy that number to the third site.
It can now apply the prescribed linear map separately in each block.
Absorb the individual scalars into the first site. The result is the full
direct sum of $B$ copies of $\LL(Y)$, of price $h(Y)+\tfrac32\lb B$.
The input and copying together cost at most $h(X)+\lb W+\tfrac12\lb B$.
\end{proof}

Let $W_1=\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$
and $Q=[I_2\ W_1]$. For each positive integer $r$ set
$W_r=W_1^{\otimes r}$ and $U_r=[I_{2^r}\ W_r]$.

\paragraph{The planar estimate.}
Pull back the system along an isometry taking the reference triangle of
\cite[Section~9.3]{A} to our ordered triangle. The price on the
reference triangle in the new system is the original price at our
sites. This uses no invariance under rotation or reflection.
With $w=1+\sqrt3$, \cite[Theorem~9.4 and Lemma~9.5]{A} give
\begin{equation*}\tag{W}\label{eq:walsh}
 h(U_{64})\ge97+\eta_{64},\qquad
 \eta_{64}=w-\tfrac52+w\lb(1-2^{64-192/w})>0.18088 .
\end{equation*}
The proof there pairs two lists at a common site. Subtracting the
diagonal blocks leaves, up to relabelling, two copies of a Walsh
table on a rectangle. Local transformations give its price without
a Gaussian cut formula. The local rules in the three
orders and \eqref{eq:walsh} in the first order suffice for all the
graph and type price bounds in this paper.

\begin{lemma}\label{lem:harmonic}
For every price in Theorem~\ref{thm:gap},
$h(Q)-5/2>0.00282625$.
\end{lemma}
\begin{proof}
For each $u\in\{0,1\}^r$, let $B_u$ use $I_2$ in positions with bit $0$
and $W_1$ elsewhere. Form the ordered pairs
$[B_u\ B_{\bar u}]$ for every $u$, where $\bar u$ flips all bits.
Each column of $Q^{\otimes r}$ is used twice. In block $u$, apply
$B_u$ to the third site. Since $W_1^2=2I_2$, we obtain
$[2^{|u|}I_{2^r}\ W_r]$, with $|u|$ the number of ones. Rescale the
first group of columns. Lemma~\ref{lem:cover} gives
$h(U_r)+r\le r h(Q)+1$. Substitute \eqref{eq:walsh} at $r=64$.
\end{proof}

\section{From edges to characters}\label{sec:fourier}
Write $\chi_m(r)=\exp(2\pi\mathrm{i}r/m)$ and
$Z_{jv}=\chi_m(vs_j)$ for $v\in C_m$.
\begin{lemma}\label{lem:fourier}
Every list of shifts as in Section~\ref{sec:circulant} satisfies
$h(\T_s)\ge h(Z)+\tfrac12\lb m$.
\end{lemma}
\begin{proof}
Adjoin a wire of size $m$ between the first two factors. Write
$t,t'$ for its labels there, so only $t=t'$ occurs. Retain these
labels. Let $\psi=\chi_{2m}$. On the three input coordinates
$x,y,(x,j)$ take respectively the Fourier rows
\[
 \psi(x(t-v)),\qquad \psi(yv'),\qquad (2m)^{-1}\psi(-xz)
\]
and keep $j$ in the third factor. All five indices
$t,t',v,v',z$ range from $0$ to $m-1$. Summing in $x$ with
$y=x+2s_j$ yields $\chi_m(v's_j)$ when
$t+v'=v+z$ modulo $2m$ and zero otherwise. Both sums lie strictly
below $2m$, so the congruence is an integer equality.

On coordinates $(v,t),(v',t'),(j,z)$ assign nonnegative integer
weights
\[
 m^2-t^2+2tv,\qquad 2(m^2-t'v'),\qquad z^2.
\]
Their sum on the support is $3m^2+(t-z)^2$. By the minimum slice
estimate \cite[Lemma~3.3]{A}, keeping only weight $3m^2$ cannot
increase the price. Indeed, in any tensor power, the minimum weight
forces the minimum in every position. Interpolating the coefficient
after scaling each coordinate by its weight as an exponent costs
only a linear number of summands in the power. The extra price per
copy therefore tends to zero.

Now $t=t'=z$ and $v=v'$. Each fixed $t$ gives the entire list $Z$.
Thus $h(Z)+\tfrac32\lb m\le h(\T_s)+\lb m$, as required.
\end{proof}

\section{A list from one orbit}\label{sec:interpolate}
The remaining issue is the cost of selecting columns of $Z$.
Let $X$ be any nonzero $q$ by $d$ complex matrix, with columns
indexed by a set $I$. For $a:I\to C_m$, let $Z_a$ have column
$i$ equal to column $a(i)$ of $Z$. The $m$ lists $Z_{a+b}$,
$b\in C_m$, use each column exactly $d$ times. In block $b$ multiply
row $j$ by $\chi_m(-bs_j)$ to recover $Z_a$. Thus Lemma~\ref{lem:cover}
gives
\begin{equation}\label{eq:rotate}
 h(Z_a)\le h(Z)+\lb d-\lb m.
\end{equation}

\begin{proposition}\label{prop:transfer}
Let $n\ge1$. If $c\mapsto \sum_j c_js_j\bmod m$ is injective
on $\{0,\ldots,n\}^q$, then
\[
 h(\T_s)\ge\tfrac32\lb m+h(X)-\lb d-\frac{3d}{2n}\lb m.
\]
\end{proposition}
\begin{proof}
Write $e(c)=\sum_j c_js_j\bmod m$. For each $i\in I$, choose
weights $w_i(v)$ such that
\[
 \prod_j X_{ji}^{c_j}=\sum_{v\in C_m}w_i(v)\chi_m(ve(c))
 \qquad(0\le c_j\le n).
\]
Indeed take $w_i(v)$ to be the sum over all $c$ of the left side times
$\chi_m(-ve(c))/m$. Summation in $v$ kills every different frequency
by the geometric series identity.

For an entry of $\LL(X)^{\otimes n}$ the two label words must agree.
Group the positions of that word by their common letter $i$. Within
each group let $c_j$ count positions with third coordinate $j$.
The preceding formula applies to this monomial. Multiplying over $i$
and expanding gives
\[
 \LL(X)^{\otimes n}=\sum_{a:I\to C_m}
     \left(\prod_i w_i(a(i))\right)\LL(Z_a)^{\otimes n}.
\]
This also holds on entries with unequal label words, where both sides
vanish. Absorb nonzero coefficients at one site and omit zero terms.
The sum bound with $m^d$ terms and \eqref{eq:rotate} now gives
\[
 n h(X)\le\tfrac32 d\lb m+n\big(h(Z)+\lb d-\lb m\big).
\]
Apply Lemma~\ref{lem:fourier}.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:gap}]
Fix $k\ge1000$, $q=2^k$ and $d=4^k$. Use $X=Q^{\otimes k}$
in Proposition~\ref{prop:transfer}. With $b=2n+1$, $m=b^q-1$ and
$s_j=b^j\bmod m$, the integers $\sum_jc_jb^j$ for $0\le c_j\le n$
are distinct by uniqueness of base-$b$ expansion. Each is strictly
less than $\sum_j(b-1)b^j=m$, since $n<b-1$. In particular, the
single-digit choices show that the shifts are distinct. Thus
\[
 h(\T_s)-\tfrac32\lb(2m)-\tfrac k2
 \ge k\big(h(Q)-5/2\big)-\tfrac32-\frac{3d}{2n}\lb m .
\]
Here $\lb m\le q(\lb n+2)$ for $n\ge1$. Choose $n$ so large that
$\tfrac32dq(\lb n+2)<n/2$. This is possible since $(\lb n)/n\to0$,
and the choice depends only on $k$. Lemma~\ref{lem:harmonic} now
bounds the right side strictly above $1/2$.

The $q$ shifts remain distinct upon doubling modulo $2m$, so the graph
is simple. Multiplication by $b$ on both sides is a permutation since
$b$ is odd and coprime to $b^q-1$. It cycles the $q$ differences since
$2b^q=2\bmod 2m$. Simultaneous translations act transitively within
each matching. This gives transitivity on edges.

For the uniform edge law both endpoints are uniform, since each matching
covers both sides exactly once. The three entropies are therefore
$\ln(2m),\ln(2m),\ln(2mq)$. Each attains the largest possible value on
its alphabet. Taking the half-sum and converting the bound from bits to
natural units proves the theorem.
\end{proof}

\section{Selecting edges with two local tests}\label{sec:extract}
The optimizer in Theorem~\ref{thm:gap} raises a sampling question.
How little structure does one need in a joint source to obtain such
a law? Consider a pair of bits with probabilities $z,x,y>0$ on
$00,10,01$, respectively, where $z+x+y=1$. The missing pair $11$
makes it possible to exclude exactly the nonedges.

\begin{proposition}\label{prop:extract}
Let $E\subseteq I\times J$ be nonempty, with $I,J$ finite. From
$2|I|+|J|$ independent copies of the bit pair, let the two parties
observe just their respective bit strings. Each can apply a deterministic
test to its own string so that, conditional on both tests passing, the
strings encode the uniform edge law by separate injections of $I,J$.
The probability of joint success is
\[
 t=|E|\,xy(zy)^{|I|-1} y z^{|J|-1}.
\]
\end{proposition}

\begin{proof}
Use two positions $(i,0),(i,1)$ per row $i\in I$ and one final
position for each $j\in J$. The first test accepts words with a
single one at $(i,0)$ for some $i$. The second accepts exactly
the following words indexed by $j$.
In each row $k$ put a one at $(k,1)$ if $(k,j)\in E$ and at
$(k,0)$ otherwise. Put a further one at the final position $j$
and zeros everywhere else. The final positions distinguish columns
with the same set of neighbours.

If $(i,j)$ is a nonedge the two strings have a common one at $(i,0)$,
an impossible outcome. For an edge the two positions of row $i$
contribute a factor $xy$. Every other row contributes $zy$ regardless
of whether it belongs to the neighbourhood of $j$. The final positions
contribute $y z^{|J|-1}$. This gives the same positive mass on each
edge and proves both assertions.
\end{proof}

\begin{corollary}\label{cor:transfer}
Write $P$ for the joint law of the two strings and $Q$ for the encoded
uniform edge law in Proposition~\ref{prop:extract}. Let $L$ be a
nonnegative functional on all joint laws of these strings, concave
under mixing whenever the conditional law of one string given the
other is fixed, for either choice of conditioning string. Then
$tL(Q)\le L(P)$.
\end{corollary}
\begin{proof}
This is \cite[Lemma~11.1]{B} applied to the two deterministic tests
in Proposition~\ref{prop:extract}. We recall the argument.
Split $P$ first by the outcome of the left test. The two branches have
a common right conditional law given the left word, using any consistent
extension on null events. Concavity and nonnegativity allow us to keep
the success branch with its probability as a prefactor. On that branch
split by the right test and apply the same argument conditioning on the
right word. A test that passes with probability one needs no split.
The two factors multiply to $t$.
\end{proof}
In \cite{B} the aim was to optimize the probability of selecting a cycle.
Here any positive probability suffices, and the target is the
uniform law on a prescribed graph.

\section{A common coordinate in several laws}\label{sec:common}
We want to apply the argument of Corollary~\ref{cor:transfer} to the
excess of the type price, first for empirical laws. One restriction
estimate will give both the matching inequality below and the
one-sided concavity needed for the tests.

Return to natural units and list the edge leg in the middle.
We continue to write $f$ for the same evaluation in this order,
as in Section~\ref{sec:four}.
For two observations $\ell:E\to I$ and $r:E\to J$ of a nonempty
finite set $E$, write
\[
 T(\ell,r)=\sum_{e\in E}e_{\ell(e)}\otimes e_e\otimes e_{r(e)},\qquad
 H(\ell,r)=\tfrac32\ln f(T(\ell,r)).
\]
We need the local rules of Section~\ref{sec:four} in this order,
including the wire law for the first and middle sites. Multiple edge labels for the
same pair have no effect. More generally, given a map $p:D\to E$, if
$\ell p$ determines $a:D\to A$ and $rp$ determines $b:D\to B$, then
$H(a,b)\le H(\ell,r)$. The middle site selects row $p(d)$ for
output $d$, reusing rows as needed. The outer sites map basis vectors
to the indicated ones. This proves invariance under relabelling with
unchanged fibres and allows us to suppress repeated edge labels.

Let $x,y$ be observations on a uniform sample of size $N>0$.
Repeat the sample $n$ times. Take all simultaneous permutations of
these $nN$ positions as the edge set, and take the resulting words
as the two observations. This gives exactly the words of the prescribed
joint type. Equal letter counts allow a bijection on each fibre, and
these bijections assemble to a permutation. Denote the price of this
tensor by $H_n(x,y)$. We will justify the limit
\[
 F(x:y)=\lim_{n\to\infty}\frac{H_n(x,y)}{nN}.
\]

\begin{theorem}\label{thm:match}
On a common nonempty uniform finite sample let $Z,A_1,\ldots,A_d$
be arbitrary observations, $d\ge1$, and write $A=(A_1,\ldots,A_d)$.
Then
\[
 F(Z:A)\le\sum_i F(Z:A_i)-(d-1)S(Z)
                 -\tfrac12\left(\sum_i S(A_i)-S(A)\right).
\]
The shared observation occupies the first site. No conditional
independence is required.
\end{theorem}

We first prove a copying bound with the exact candidate count.
It yields a finite inequality for transitive graphs, which we apply
to the product of two type classes.

\begin{lemma}\label{lem:lists}
Let $R$ be a positive integer. On the support of a nonzero tensor
$X$ with indices $(i,e,j)$ suppose $i$ and $e$ separately determine
a label $w$, and $e$ also determines $j$. For each $j$ let $C_j$
be the set of possible $w$ there, with $|C_j|\le R$.
Appending $w$ to $j$ increases $H$ by
at most $\tfrac12\ln R$.
\end{lemma}
\begin{proof}
Colour all labels independently and uniformly with $2R$ colours.
Fix a used middle index $e$ with pair $(j,w)$. At most $R-1$
other labels in $C_j$ compete with $w$. Each has probability
$1/(2R)$ of sharing its colour. By the union bound the probability
of failure at $e$ is at most $(R-1)/(2R)<1/2$.

In $s$ independent rounds the probability of missing some used
$e$ is at most $|E|2^{-s}$. Here $E$ denotes the middle index set.
Take $2^s>|E|$ and fix successful colourings. Assign each used $e$ to
its first successful round. In that round project the middle leg
onto the assigned coordinates, then copy the colour from the first
two sites to the last by \cite[Lemma~3.4]{A}. At $j$ the colour
uniquely specifies $w$ among $C_j$. Sum the resulting tensors over
rounds in the same output space. Every entry is recovered exactly once.
The additional cost is at most
$\tfrac12\ln(2R)+\tfrac32\ln s$.

Let $X'$ denote the tensor with $w$ appended. For $m\ge1$ copies
the product lists have size at most $R^m$. Take $s=m|E|$, since
$2^{m|E|}>|E|^m$. By multiplicativity the preceding estimate gives
\[
 f(X')^m\le m|E|(2R^m)^{1/3}f(X)^m .
\]
Taking $m$th roots and letting $m$ tend to infinity gives
$f(X')\le R^{1/3}f(X)$, as required.
\end{proof}

\begin{lemma}\label{lem:orbit}
Let $G$ be a finite group, and $\ell,r$ observations on $G$ whose
fibres are preserved as partitions by every left translation. For any
map $p:D\to G$ from a finite nonempty set, write
$V(a)=\ln|\operatorname{im}a|$. Then
\[
 H(\ell p,rp)-V(\ell p)-\tfrac12 V(rp)
 \le H(\ell,r)-V(\ell)-\tfrac12 V(r).
\]
\end{lemma}
\begin{proof}
Each $g\in G$ permutes the attained labels by $\ell(a)\mapsto\ell(ga)$,
with inverse induced by $g^{-1}$, and likewise for $r$.
In table $g$ take row $d\in D$ from source edge $gp(d)$.
For an attained first-site label $i$ the possible tables are
\[
 U_i=\{g:g^{-1}i\in\operatorname{im}(\ell p)\}.
\]
For uniform $g$ the label $g^{-1}i$ is uniform on
$\operatorname{im}\ell$ by transitivity. Thus their maximum
number $L$ satisfies $L|\operatorname{im}\ell|=|G|\,|\operatorname{im}(\ell p)|$.
Likewise $R|\operatorname{im}r|=|G|\,|\operatorname{im}(rp)|$
for the maximum candidate count at the last site.

Adjoin $L$ labels shared by the first and middle sites. For each $i$
assign each member of $U_i$ a distinct label. The middle site can
select exactly the source edge and label for each $(d,g)$. The
first site reads $g$ and recovers $\ell(p(d))$ by acting with $g^{-1}$.
Copy $g$ to the last site by Lemma~\ref{lem:lists} at cost
$\tfrac12\ln R$. That site can likewise recover $r(p(d))$. The output
is the direct sum of $|G|$ copies of the desired tensor. Thus
\[
 H(\ell p,rp)+\tfrac32\ln |G|
 \le H(\ell,r)+\ln L+\tfrac12\ln R.
\]
The two counts give the result.
\end{proof}

\begin{proposition}\label{prop:finite}
For $d\ge1$ let $z,x_1,\ldots,x_d$ be observations on a finite group
whose fibre partitions are preserved by left translation. Set $x=(x_1,\ldots,x_d)$.
Then
\[
 H(z,x)-V(z)-\tfrac12V(x)
 \le\sum_i\left(H(z,x_i)-V(z)-\tfrac12V(x_i)\right).
\]
\end{proposition}
\begin{proof}
For two observations apply Lemma~\ref{lem:orbit} on $G\times G$
to $\ell(g,h)=(z(g),z(h))$, $r(g,h)=(x_1(g),x_2(h))$ and
$p(g)=(g,g)$. The two independent copies give additive prices and
additive $V$ values. After restriction, the first observation has the
fibres of $z$ and the last records both $x_1,x_2$. This is the desired
inequality. Grouping the first $d-1$ observations and repeating the
two-variable case proves the general statement.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:match}]\label{pf:limit}
Concatenating permuted samples in blocks of sizes $nN,mN$ gives
a restriction of the class at $(n+m)N$. Hence the price $H_n$ is
superadditive. It is at most $nN$ times the original sample tensor
price by restriction from independent copies. Fekete's lemma gives
the asserted limit, equal to the supremum of $H_n/(nN)$.

For an observation with $a$ letters let $c_i$ be the counts in the
repeated sample of length $M=nN$. Under position permutations its
logarithmic image size is
\[
 V=\ln(M!)-\sum_i\ln(c_i!),
\]
since its stabilizer permutes each fibre independently. For $u\ge1$
put $E_u=\ln(u!)-u\ln u+u$, with $E_0=0$. Then
$0\le E_u\le1+\ln u$. Indeed $E_1=1$ and
$E_{u+1}-E_u=1-u\ln(1+1/u)$ lies between $0$ and
$\ln(1+1/u)$ by applying $\ln t\le t-1$ to $1+1/u$ and
its reciprocal. Using $0\ln0=0$, subtraction yields
\[
 |V-MS|\le (a+1)(1+\ln M),
\]
where $S$ is the entropy of the observation. Thus $V/M\to S$
also when some letters have zero count.

Act on the words by $g\mapsto x\circ g^{-1}$ for position
permutations $g$. Each fibre partition is preserved by left
translation. Apply Proposition~\ref{prop:finite} to the resulting
observations, divide by $nN$ and pass to the limit with $d$ fixed.
\end{proof}

\section{One-sided disclosure}\label{sec:disclosure}
For a uniform finite sample with observations $X,Z$ write $P$ for
the empirical joint law and set
\[
 F(P)=F(X:Z),\qquad \Delta(P)=F(P)-D(P).
\]
Permuting the original sample does not change $F$, and repeating it
a fixed positive number of times just takes a subsequence in its
definition. Thus two realizations of the same law agree, by repeating
to equal lengths and matching the fibres of the joint observations.
Injective changes of the two alphabets also preserve $F$ and $\Delta$.

\begin{lemma}\label{lem:dominance}
For observations as in Lemma~\ref{lem:orbit} we have
\[
 \tfrac12\big(V(\ell)+V(r)+V(\ell,r)\big)
 \le H(\ell,r)\le V(\ell)+V(r).
\]
In particular, $\Delta(P)\ge0$ for every empirical joint law.
\end{lemma}
\begin{proof}
If one observation is constant, the graph tensor is a wire between the
other site and the edge site after repetitions are suppressed. For the
upper bound, start with $\ell$ constant and retain $r$. Adjoin a wire
of size $|\operatorname{im}\ell|$ from the first site to the edge site.
The edge site can now select precisely the label needed for $\ell$.
This bound works for arbitrary observations.

For the lower bound take $p$ in Lemma~\ref{lem:orbit} to be the
inclusion of the fibre of $\ell(1)$. Set $v=V(rp)$. The price on
this fibre is $v$ by the wire rule. Every other fibre has at most
$\exp v$ different right labels, by translating it to this one.
Thus $V(\ell,r)\le V(\ell)+v$, and the lemma gives
\[
 H(\ell,r)\ge V(\ell)+\tfrac12 V(r)+\tfrac12 v .
\]
Apply this estimate to the permuted words in the proof of
Theorem~\ref{thm:match}. Their paired observation has the same fibres
as the orbit of the paired word. Dividing by the word length and using
the three entropy limits proves the final claim.
\end{proof}

\begin{lemma}\label{lem:disclosure}
Concatenate two finite samples, of relative sizes $\lambda,1-\lambda$,
with empirical laws $P_1,P_2$ and pooled law $P$. Then
$F-S(X)-\tfrac12 S(Z)$ at $P$ is at least its weighted average over
the two samples. If the conditional laws of $Z$ given $X$ agree
where both are defined, then
\[
 \Delta(P)\ge\lambda\Delta(P_1)+(1-\lambda)\Delta(P_2).
\]
Both statements also hold with the roles of the sites exchanged.
\end{lemma}
\begin{proof}
Repeat the two samples equally many times. In the permutation group
on all positions, restrict to the product of the permutation groups
on the two blocks. Lemma~\ref{lem:orbit} bounds $H-V(X)-V(Z)/2$
on this product by the same quantity on the full group, with
$X,Z$ here denoting the word observations. On the product all
three terms add. Divide by the total length and take limits.

To obtain $\Delta$ one must further subtract
$(S(X,Z)-S(X))/2$. The difference of entropies is the average over
positions with pair $(i,j)$ of the logarithm of the row count divided
by the count of $(i,j)$. On every occupied pair this ratio is unchanged
by pooling if both samples have the same conditional law in each
shared row. The difference therefore averages exactly. Reversing the
order of the outer sites and their evaluation gives the other direction.
\end{proof}

In particular, a split by a test on $X$ gives disjoint row sets,
so the conditional law requirement holds. A second test on $Z$
in the selected sample gives disjoint column sets there.
Discarding the failure terms by Lemma~\ref{lem:dominance} proves
the bound in Corollary~\ref{cor:transfer} for such empirical tests
with $L=\Delta$. A split with no failures is the identity.

\begin{proposition}\label{prop:transitive}
If a finite nonempty simple bipartite graph admits an edge-transitive
action preserving both sides, its uniform edge law $U_E$ satisfies
$F(U_E)=H(\T_G)$. In particular the graph in
Theorem~\ref{thm:gap} satisfies $\Delta(U_E)>\tfrac12\ln2$.
\end{proposition}
\begin{proof}
For any word of $n$ edges let $H'$ be the price of its joint type
class with both endpoint words as observations. Transform the word
by every element of the group of edge permutations preserving the two
endpoint partitions. The classes all have price $H'$ by relabelling.
Concatenate these words over the group. Every edge occurs equally
often, since composing with a fixed group element permutes the blocks
and carries the occurrences of any chosen edge to those of any other.
The class of this concatenation contains the product of all the classes
by restricting permutations to the separate blocks. Its normalized
price is therefore at least $H'/n$, and at most $F(U_E)$ by the
supremum formula.

Project the edge leg of $\T_G^{\otimes n}$ according to the edge
counts. There are at most $(n+1)^{|E|}$ classes, each costing at
most $nF(U_E)$ by the preceding paragraph. Their ordinary sum recovers
the power, so
\[
 nH(\T_G)\le nF(U_E)+\tfrac32 |E|\ln(n+1).
\]
Divide by $n$ and let $n$ grow. The reverse inequality follows by
restriction from the full power. The gap follows since $U_E$
maximizes $D$ for the graph in Theorem~\ref{thm:gap}.
\end{proof}

\section{From a rectangle to a strict inequality}\label{sec:rectangle}
Let $B$ be the set of all edges of $G$ in a given rectangle of
rows and columns, and assume $B$ is nonempty. The rectangle may
contain missing pairs. Write $U_B$ for the uniform law on $B$.

\begin{proposition}\label{prop:rectangle}
Suppose that $P$ is any edge law, with $P(e)=w$ on $B$. Then
\[
 H(\T_G)\ge D(P)+|B|w\,\Delta(U_B).
\]
In particular $H(\T_G)\ge D(P)$ for every $P$.
\end{proposition}
\begin{proof}
Give every edge $e$ exactly $\lfloor nP(e)\rfloor+1$ occurrences and
normalize by the sample size $N$, obtaining $P_n$. The bounds
$n\le N\le n+|E|$ imply $P_n\to P$. The price $F(P_n)$ is at most
$H(\T_G)$ by restriction from powers. Test first for membership in
the row set, then for membership in the column set. All edges in $B$
have the same positive multiplicity. The accepted sample therefore has
law $U_B$. The two applications of Lemma~\ref{lem:disclosure} give
\[
 H(\T_G)\ge F(P_n)\ge D(P_n)+P_n(B)\Delta(U_B).
\]
Pass to the limit by continuity of $-t\ln t$ at all $t\ge0$ with
value zero at zero. Only the entropy and the probability of acceptance
vary on the right. The last assertion follows by using a single edge
and Lemma~\ref{lem:dominance}.
\end{proof}

\begin{lemma}\label{lem:path}
Suppose $G$ contains an induced three-edge path and $P$ gives all
three edges positive probability. There is a number $\eps>0$,
depending on $G,P$ but independent of the price, such that
$H(\T_G)>D(P)+\eps$.
\end{lemma}
\begin{proof}
Use labels $00,10,01$ for the path, with probabilities $z,x,y$,
respectively. The missing pair is $11$. Fix the graph $G_s$ of
Theorem~\ref{thm:gap} at $k=1000$, with vertex sets $I',J'$
and edge set $E'$, and put $N=2|I'|+|J'|$. Take $N$ independent
copies of $P$. On each side require that only the two path vertices
on that side occur, and apply the test of Proposition~\ref{prop:extract}
for $G_s$. This selects a rectangle of the graph power whose edges
are in bijection with $E'$, by the separate encodings there. The
mass of each such edge is
\[
 w=xy(zy)^{|I'|-1}y z^{|J'|-1}.
\]
The product calculation uses the original masses even if $x+y+z<1$.

The graph tensor of this power agrees with the tensor power up to
local relabelling. The score of the product law is $ND(P)$, since
each marginal is a product and expanding the logarithm on the positive
support gives additive entropy. Propositions~\ref{prop:rectangle}
and~\ref{prop:transitive} yield
\[
 NH(\T_G)\ge ND(P)+|E'|w\,\Delta(U_{E'})
             >ND(P)+|E'|w\,(\ln2)/2 .
\]
Take $\eps=|E'|w\,(\ln2)/(2N)$.
\end{proof}

\section{The optimizer and the components}\label{sec:classification}
We finish by showing that every induced path is visible to a
maximizing law. We include the optimizer argument from the
accompanying library \texttt{ATG.B.Optimizer}.

\begin{lemma}\label{lem:optimizer}
There is a unique law $P_*$ maximizing $D$. It has positive mass
on every edge. A positive law $Q$ maximizes $D$ precisely when
$W_Q(i,j)=Q(i,j)Q_X(i)Q_Z(j)$ is constant on $E$, in which case
the constant is $\exp(-2D_G)$.
\end{lemma}
\begin{proof}
Continuity and compactness give a maximizer $P$. Fix an edge $e$
and put $Q=(P+t\delta_e)/(1+t)$ for $t>0$. Cross entropy gives
\[
 S(P)\le-\sum_{a:P(a)>0}P(a)\ln Q(a)
       =(1+t)S(Q)+t\ln Q(e).
\]
Indeed $\ln u\le u-1$ applied to $Q(a)/P(a)$ gives the inequality,
strict unless $P=Q$. Apply it also to each marginal. Summing and
using $D(Q)\le D(P)$ gives $\ln W_Q(e)\ge-2D(P)$. Taking $t$ to
zero in the product gives $W_P(e)\ge\exp(-2D(P))$, so every edge
has positive mass. The average of $\ln W_P$ under $P$ is $-2D(P)$.
Thus equality holds on every edge.

Conversely, if $Q$ is positive and $W_Q$ constant, applying the same
cross-entropy inequalities to any other law $R\ne Q$ gives
$2D(R)<-\sum_e R(e)\ln W_Q(e)=2D(Q)$.
\end{proof}

\begin{proof}[Equality in Theorem~\ref{thm:classification}]
The lower bound is Proposition~\ref{prop:rectangle}. A component
is described by chains of edges sharing successive endpoints.
In the absence of an induced three-edge path, any three corners
of a rectangle force the fourth. In particular, if we can join
the row of $a$ to the column of $b$ and the row of $b$ to the
column of $c$, we can join the row of $a$ to the column of $c$
using the edge $b$ as the third corner. Repeated endpoints give
this conclusion directly. Induction along a chain now makes each
component complete bipartite. Conversely any induced path of this
form witnesses an incomplete component. When one exists, apply
Lemma~\ref{lem:path} to the positive maximizer of Lemma~\ref{lem:optimizer}.
The resulting gap works for all prices. We prove the numerical
bound in Corollary~\ref{cor:effective}.

Finally let each component be complete bipartite and give all edges
in $C$ the unnormalized mass $|C|^{-1/3}$. At each edge the two
endpoint degrees multiply to $|C|$, so the product of its mass and
the two incident marginal masses is $1$. The normalizing sum is $s$
in the theorem. Hence $W_{P_*}=s^{-3}$ and Lemma~\ref{lem:optimizer}
gives $D_G=\tfrac32\ln s$. By the upper bound argument in
Lemma~\ref{lem:dominance} a complete component costs at most $\ln|C|$,
as its numbers of left and right labels multiply to $|C|$. Its
multiplicative value is at most $|C|^{2/3}$. Summing the component
tensors gives $f(\T_G)\le s$, as required.
\end{proof}

\section{Type prices on the closed simplex}\label{sec:continuous}
The rectangle argument used only empirical values of $\Delta$. We now
extend $F$ itself. For graph spectral points, Vrana's probabilistic
refinement on vertex laws has analogous concavity, maximization and
mutual information bounds \cite[Theorem~1.1 and Propositions~3.5, 3.7]{Vrana}.
Here the laws are on edges, and tensor products take the place of
strong graph products. The maps must act separately at the two
endpoints and the edge site.

Throughout this section $X,Z$ may be any two maps
on a finite probability space. Use the mutual information
$I(X;Z)=S(X)+S(Z)-S(X,Z)$ and write
\[
 K(X:Z)=S(X)+S(Z)-F(X:Z)=\tfrac12 I(X;Z)-\Delta(X:Z).
\]
The notation $\Delta(X:Z)$ refers to the joint law of the observations,
also when the map to the pair fails to be injective.

\begin{theorem}\label{thm:continuous}
For fixed finite alphabets, $F$ extends continuously to all joint laws,
including the boundary. On every finite nonempty graph,
\[
 H(\T_G)=\max_{P\text{ on }E}F(P).
\]
Moreover $0\le\Delta(X:Z)\le I(X;Z)/2$, and
Theorem~\ref{thm:match} holds for arbitrary real probabilities, in
either orientation. In particular for $A=(A_i)_{i=1}^d$ and
any $Z$,
\begin{equation}\label{eq:realmatch}
 K(A:Z)\ge\sum_i K(A_i:Z)
      -\tfrac12\left(\sum_i S(A_i)-S(A)\right).
\end{equation}
\end{theorem}

\begin{proof}
We bound the cost of changing an empirical law $P$ into another
empirical law $Q$ on the same alphabet $\mathcal A$ of sample
outcomes. Apply the same fixed observation maps to the two laws.
Write $F(P),F(Q)$ for their type prices. Define a law $R_{P,Q}$ on
$\{\ast\}\sqcup\mathcal A$ by
\[
 R_{P,Q}(\ast)=\sum_a\min(P(a),Q(a)),\qquad
 R_{P,Q}(a)=\max(Q(a)-P(a),0).
\]
Take samples of equal length, repeating if necessary. Match as many
occurrences as possible of each common letter and pair the remaining
positions arbitrarily. In a matched position send the symbol $\ast$,
and elsewhere send the new letter. The resulting message word has
law $R_{P,Q}$.

In any number of repetitions, adjoin to the old type tensor an
index shared by all three sites that runs over the orbit of the
message word. The edge site, indexed by permutations, keeps exactly
the corresponding permutation of the message. Each endpoint can
recover its new word. Where it sees $\ast$ it keeps its own old
letter, and elsewhere it applies its observation map to the letter
in the message. These local maps give the new type tensor. Passing
to normalized limits gives
\begin{equation}\label{eq:edit}
 F(Q)\le F(P)+\tfrac32 S(R_{P,Q}).
\end{equation}

The rightmost term is continuous in both laws and vanishes on the
diagonal. Along every sequence of empirical laws converging to a
fixed law, \eqref{eq:edit} in both directions therefore gives a
Cauchy sequence of prices. Empirical approximations exist by the
rounding in Proposition~\ref{prop:rectangle}. Interlacing gives
the same limit for every approximation. Passing to limits preserves
\eqref{eq:edit}, hence gives continuity. Taking observations before
or after this extension gives the same answer because taking a
marginal is linear and continuous. This also permits unused letters.

For any edge law, restriction from the full tensor powers gives
$F(P)\le H(\T_G)$ first for empirical laws and then by continuity.
The maximum exists by compactness. Every exact class of length $n$
costs at most $n$ times this maximum by the supremum formula.
The count argument of Proposition~\ref{prop:transitive} gives the
reverse inequality with error $\tfrac32 |E|\ln(n+1)/n$, which
vanishes.

Apply both bounds of Lemma~\ref{lem:dominance} to the permuted
samples and pass to limits to obtain the bounds on $\Delta$. To
extend Theorem~\ref{thm:match}, approximate the underlying law of all
observations together. Each term has a limit by the preceding argument.
Reverse the order of the observations and the evaluation to put $Z$
on the right. Substitution of $K$ gives \eqref{eq:realmatch}.
\end{proof}

\begin{proposition}\label{prop:coarse}
If $B$ is a function of $X$, then $K(B:Z)\le K(X:Z)$.
The analogous inequality holds for a function of $Z$.
\end{proposition}
\begin{proof}
First let $x,b,y$ be observations on a finite group with
translation-invariant fibre partitions and $b$ a function of $x$.
For each attained $i$ choose $a_i$ with $b(a_i)=i$. Let $W$ be
the set of $x$-values on the fibre of $b(1)$. Translation by $a_i$
injects $W$ into the $x$-values above $i$. The images for distinct
$i$ are disjoint. Hence $\ln|W|\le V(x)-V(b)$.

Starting with the tensor of $b,y$, adjoin a wire with labels $W$
between the first site and the edge site. On edge $g$ the latter
selects the label $x(a_{b(g)}^{-1}g)$, which belongs to $W$. The
first site knows $b(g)$ and can recover $x(g)$ by the action of
$a_{b(g)}$. Consequently
\[
 H(x,y)-V(x)\le H(b,y)-V(b).
\]
Apply this inequality to simultaneous permutations of repeated
samples. Divide by their length, take limits, and then approximate
the underlying law, keeping the same maps. Adding $S(Z)$ to the
negatives of the two sides gives the stated inequality. The argument
also applies with the sites exchanged.
\end{proof}
\section{Disclosure and independent products}\label{sec:joint}
Varying a marginal with the conditional law fixed also occurs in
interactive source coding \cite[Definition~1 and Theorem~1]{MI}
and in the local concavity formulation of concealed information
\cite[Lemma~2]{FHLY}. Here we derive concavity for the excess of
the type price from the restriction argument in
Section~\ref{sec:common}. We next identify when a coarsening
preserves this excess and bound the cost of joining two pairs.

\begin{proposition}\label{prop:channel}
The functions $F$ and $F-S(X)-S(Z)/2$ are concave in the law.
If $P=\sum_w t_w P_w$ is a finite mixture in which all conditional
laws of $Z$ given $X$ agree on shared rows, then
\[
 \Delta(P)\ge\sum_w t_w\Delta(P_w).
\]
The same conclusions hold with the roles of the sites exchanged.
\end{proposition}
\begin{proof}
For two empirical laws, initially mix in the proportions of the two
sample lengths. The inequality for $F$ follows by concatenation.
Indeed, for any common repetition count one may permute the two
samples separately within their blocks, giving the product of the
two classes as a restriction of the pooled class. Divide by total
length and take limits. Lemma~\ref{lem:disclosure} proves the
corresponding inequality for the corrected function.

For any two empirical laws one can repeat the samples to equal lengths
and then take any positive numbers of copies of the two samples.
This realizes all positive rational proportions. Continuity gives
arbitrary laws and mixing weights, including endpoints. This first
step has no conditional independence constraint.

Now fix the common channel $c_{ij}=P(Z=j\mid X=i)$. The equations
$P(i,j)=P_X(i)c_{ij}$ define a convex part of the simplex, and on
this set
\[
 S(X,Z)-S(X)=-\sum_{i,j}P(i,j)\ln c_{ij},
\]
with null terms omitted. This follows by expanding the logarithm at
each positive entry. Subtracting half this linear expression from the
corrected function proves concavity of $\Delta$ on the stated set.
The finite-mixture assertion follows by Jensen's inequality.
\end{proof}

\begin{theorem}\label{thm:refine}
Let $B=b(X)$. If $X$ and $Z$ are conditionally independent given
$B$, then
\[
 K(X:Z)=K(B:Z),\qquad \Delta(X:Z)=\Delta(B:Z).
\]
The same conclusions hold for coarsening $Z$ with the corresponding
conditional independence hypothesis.
\end{theorem}
\begin{proof}
The channel from $X$ to $Z$ has the form $c_{b(i),j}$.
Summing over $i$ above each $k$ shows that the channel from $B$
is $c_{kj}$ on occupied rows. The entropy identity in
Proposition~\ref{prop:channel} gives $I(X;Z)=I(B;Z)$.
Proposition~\ref{prop:coarse} therefore gives
$\Delta(X:Z)\le\Delta(B:Z)$.

For the other direction choose a random table $s$ assigning a
fine letter $s(k)$ to each coarse letter $k$. Draw the entries
independently with laws $d_k$. If $P_B(k)>0$ take $d_k=P_{X\mid B=k}$.
Otherwise take $d_k$ uniform on the entire alphabet of $X$, even if
$b^{-1}(k)$ is empty. For fixed $s$, the observation $(B,s(B))$
has the same fibres as $B$. Paired with $Z$, it therefore has the
same gain $\Delta(B:Z)$ by relabelling. All these pairs have the
same conditional channel from $(k,i)$ to $j$, namely $c_{kj}$.

Mixing these laws with weights $\prod_k d_k(s(k))$ gives exactly
the law of $((B,X),Z)$. Indeed the weights sum to one by expansion
of the product, and summing those with $s(k)=i$ gives $d_k(i)$.
The resulting mass at $((k,i),j)$ is $P_B(k)d_k(i)c_{kj}$, which
vanishes on unused rows. Proposition~\ref{prop:channel} now gives
$\Delta(X:Z)=\Delta((B,X):Z)\ge\Delta(B:Z)$. The identity for $K$
follows from $I(X;Z)=I(B;Z)$.
\end{proof}

\begin{theorem}\label{thm:join}
Let $U=(X,Y)$ and $V=(X',Y')$ be two pairs on any common finite
probability space. Then
\[
 0\le F(X:Y)+F(X':Y')-F\big((X,X'):(Y,Y')\big)
 \le\tfrac32 I(U;V).
\]
In particular the type price is additive on independent products.
\end{theorem}

To prove the upper bound on the difference we need a reverse
restriction estimate. Lemma~\ref{lem:orbit} controlled the cost of
restricting by the two endpoint counts. The reverse bound uses
the number of different pairs.

\begin{lemma}\label{lem:reverse}
In the setting of Lemma~\ref{lem:orbit},
\[
 H(\ell,r)\le H(\ell p,rp)
       +\tfrac32\big(V(\ell,r)-V(\ell p,rp)\big).
\]
\end{lemma}
\begin{proof}
Let $z=(\ell,r)$, $M=|G|$ and
$S=\{g:z(g)\in\operatorname{im}(zp)\}$, with $L=|S|>0$.
All nonempty fibres of $z$ have equal size, since translation
between representatives bijects the fibres. Hence
$M/L=|\operatorname{im}z|/|\operatorname{im}(zp)|$.

We use the covering argument of \cite[Lemma~3.1]{Vrana}.
Let $k=\lfloor (M/L)\ln M\rfloor+1$.
There are translations $t_1,\ldots,t_k$ for which every $g$ has
$t_i g\in S$ for some $i$. Indeed the number of lists missing a
fixed $g$ is $(M-L)^k$. Thus the proportion missing some $g$ is
at most $M(1-L/M)^k\le M\exp(-kL/M)<1$.
Assign each $g$ to one successful translation. In the part assigned
to $i$, the edge site selects a row $d$ with $z(pd)=z(t_i g)$.
Each endpoint can invert $t_i$ on its own labels. The resulting
part is obtained from the restricted tensor by local maps.
Summing over $i$ and using $kL\le M(1+\ln M)$ gives
\[
 H(\ell,r)\le H(\ell p,rp)+\tfrac32
       \left(\ln(M/L)+\ln(1+\ln M)\right).
\]
Apply this construction on $G^n$ using $S^n$ and the product maps.
Both prices multiply by $n$, and the logarithmic terms become
$n\ln(M/L)$ and $\ln(1+n\ln M)$. After division by $n$ the latter
vanishes. Use the count above to finish.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:join}]
For a common empirical sample take the group of position permutations,
and use the word observations for the four variables. In the product
of two groups let the first act on the first pair and the second
on the second pair. The price is the sum of the two class prices.
Restrict to the diagonal subgroup. The new observations record both
left words and both right words, giving the class of the joined pair.
This proves the first inequality at the class level. By
Lemma~\ref{lem:reverse}, the drop in price is at most $3/2$ times
the sum of the logarithmic orbit sizes of the two paired words
minus the logarithmic orbit size of their joint word. Here writing
two words together or taking one word of pairs gives the same fibres.

Repeat the sample, divide by total length and apply the entropy
limits in the proof of Theorem~\ref{thm:match}. This gives precisely
the claimed upper bound. Approximation as in
Theorem~\ref{thm:continuous} handles all real laws. On a product of
laws, taking separate observations gives the product of the two
observed laws by summing in each variable. The conditional law of
$V$ is constant on the occupied rows of $U$, so the entropy identity
of Proposition~\ref{prop:channel} gives $I(U;V)=0$.
The factor $3/2$ is attained when $X=Y=X'=Y'$ is a fair bit.
Each of the three type prices then equals the diagonal price
$\tfrac32\ln 2$ by Proposition~\ref{prop:transitive}, while
$I(U;V)=\ln 2$.
\end{proof}

\paragraph{A uniform three-edge law.}
Write $U_3$ for the uniform law on $00,10,01$. Its excess is bounded
below by a positive constant independent of the price. Indeed use
the construction in Lemma~\ref{lem:path} with $P=U_3$. Apply
Proposition~\ref{prop:channel} first to the left test, then to the
right test on the successful branch. A test that depends on one
endpoint preserves the conditional law of the other given that
endpoint. Discard the other branches by nonnegativity. Additivity
on independent products and Proposition~\ref{prop:transitive} give
\[
 N\Delta(U_3)\ge |E'|3^{-N}\Delta(U_{E'})
    > |E'|3^{-N}(\ln 2)/2 .
\]
This controls the specified law, whereas comparing maxima alone
would only give a witness law that might depend on the price.

\section{A coefficient from three edges}\label{sec:alpha}
Fix the price. Write $P_{xy}$ for the law with masses $1-x-y,x,y$
on $00,10,01$, respectively. For $s,t\ge0$ set $w=1+s+t$ and
$B(s,t)=w\Delta(P_{s/w,t/w})$. Thus the central edge has
unnormalized mass one.

\begin{theorem}\label{thm:alpha}
The limit
\[
 \alpha_H=\lim_{u\downarrow0}
    \frac{(1-2u)\Delta(P_{uu})}{u^2}
 =\sup_{s,t>0}\frac{B(s,t)}{st}
 =\lim_{u\downarrow0}\frac{\Delta(P_{uu})}{I(P_{uu})}
\]
exists and is at most $1/2$. There is a $\delta>0$ such that
$\alpha_H>\delta$ for every price as in
Theorem~\ref{thm:classification}. For all $x,y\ge0$ with $x+y<1$,
\begin{equation}\label{eq:three}
 \Delta(P_{xy})\le\alpha_H\frac{xy}{1-x-y}.
\end{equation}
\end{theorem}

\begin{proof}
Write $z=1-x-y>0$. Expansion of the three entropies gives
\[
 I(P_{xy})=-x\ln(1-y)-y\ln(1-x)-z\ln(1+xy/z).
\]
Using $\ln a\le a-1$ on all three logarithms gives
$I(P_{xy})\ge xy$. Applying it instead to the three reciprocals
gives
\[
 I(P_{xy})\le
 \frac{xy}{1-y}+\frac{xy}{1-x}-\frac{zxy}{z+xy}
 =\frac{xy}{(1-x)(1-y)}\le\frac{xy}{z}.
\]
Theorem~\ref{thm:continuous} now gives $0\le B(s,t)\le st/2$.

For fixed $t$, the conditional law of the right bit given the
left bit is fixed as $s$ varies. It has success probability
$t/(1+t)$ at zero and zero at one. A convex combination of
unnormalized triples $(1,s,t)$ becomes a mixture of the corresponding
laws after weighting the coefficients by their total masses and
renormalizing. Proposition~\ref{prop:channel} thus gives concavity of
$B$ in $s$. Exchanging the sites gives concavity in $t$ as well.
Since $B$ vanishes on the axes, $B(s,t)/(st)$ is nonincreasing in
each argument for $s,t>0$. As both arguments tend to zero through
positive values, the ratio therefore tends to its supremum.
Indeed, once both arguments are below any fixed positive pair, the
ratio dominates its value at that pair.

Putting $s=x/z,t=y/z$ gives $B(s,t)/(st)=z\Delta(P_{xy})/(xy)$
for $x,y>0$, proving \eqref{eq:three}. On either axis the bound
on $I$ suffices. Taking $x=y=u$ gives the first limit. The bounds
on $I$ squeeze $(1-2u)I(P_{uu})/u^2$ between $1-2u$ and one,
giving the last limit.

For positivity take $x=y=1/3$ in \eqref{eq:three}. Then
$\alpha_H\ge 3\Delta(U_3)$, with a common positive lower bound by
the preceding construction.
\end{proof}

\subsection{Splitting a rare event}\label{sec:rare}
Put $c=1/2-\alpha_H$. Thus $0\le c<1/2$. We will need a lower
estimate for $K$ when the left bit is rare and the right bit has
a fixed probability. Direct use of \eqref{eq:three} would give a
factor $y/(1-y)$. Splitting the right event replaces this factor by
a logarithm.

\begin{lemma}\label{lem:or}
For $x,y\ge0$ with $x+y<1$ we have
\[
 K(P_{xy})\ge x R(x,y),\qquad
 R(x,y)=-\tfrac12\ln(1-y)+\alpha_H\ln\left(1-\frac{y}{1-x}\right).
\]
For fixed $y<1$ and $p\ge0$, $R(up,y)\to-c\ln(1-y)$ as
$u\downarrow0$.
\end{lemma}
\begin{proof}
Suppose $x>0$. Put $a=-\ln(1-y/(1-x))$. For an integer $k\ge1$
let $b=1-\exp(-a/k)$. Given a left success of probability $x$,
take all $k$ right bits zero. Otherwise take them independent
with success probability $b$. Their logical OR has probability
$(1-x)(1-(1-b)^k)=y$. The conditional law of the left bit given
the right word depends only on its OR. A nonzero word forces a
left failure. On the zero word the left success probability is
$x/(x+(1-x)(1-b)^k)$. By Theorem~\ref{thm:refine}, replacing the
word by its OR preserves $\Delta$.

Conditional independence of the right bits given the left implies
that the conditional entropy of the word is the sum of the conditional
entropies of the bits. Indeed the logarithm of the product law adds
on the positive support in each row. Subtracting the three-entropy
scores in Theorem~\ref{thm:match}, extended by
Theorem~\ref{thm:continuous}, now gives
\[
 \Delta(P_{xy})\le k\Delta(P_{x,(1-x)b})
 \le k\alpha_H x\frac b{1-b}
 \le\alpha_H x a\exp(a/k).
\]
The second inequality is \eqref{eq:three} and the last uses
$1-\exp(-a/k)\le a/k$. Let $k$ tend to infinity.
The expansion for $I(P_{xy})$ in the preceding proof also gives
$I(P_{xy})\ge-x\ln(1-y)$, by bounding just the last two logarithms.
Subtracting the upper bound for $\Delta$ from $I/2$ proves the claim.
At $x=0$ use $K\ge0$. The limit follows by continuity.
\end{proof}

\section{The sharp bound for all finite laws}\label{sec:sharp}
We first extract information about each row by almost always
erasing the left observation. The resulting inequality sees only
the allowed columns and the two marginals. To recover the full
mutual information we will change the graph on which we use it.

\begin{lemma}\label{lem:forbidden}
Let $p,q$ be the marginal laws of $X,Z$. For each $i$ choose a set
$V_i$ of columns with $v_i=q(V_i)<1$ such that every sample point
$a$ with $X(a)=i$ satisfies $Z(a)\notin V_i$. Then
\[
 K(X:Z)\ge c\sum_i p_i\ln\frac1{1-v_i}.
\]
\end{lemma}
\begin{proof}
Let $A$ equal $X$ with probability $u\in(0,1)$ and a new symbol
otherwise, with the choice independent of $(X,Z)$. Both branches
have the same $Z$-marginal. By Proposition~\ref{prop:channel},
$F(A:Z)-S(A)-S(Z)/2=S(Z)/2-K(A:Z)$ is concave along the segment
joining their laws, so $K$ is convex there. A constant left observation
gives $I=K=0$, so $K(A:Z)\le uK(X:Z)$.

The indicators $A_i=\mathbf 1_{\{A=i\}}$ for the original
letters jointly determine $A$, with all zeros for the new symbol.
The terms $-up_i\ln(up_i)$ cancel in
\[
 \sum_i S(A_i)-S(A)
   =-\sum_i(1-up_i)\ln(1-up_i)+(1-u)\ln(1-u)
   \le u-(1-u)u=u^2.
\]
Here $-a\ln a\le1-a$ and $\ln a\le a-1$ for $a>0$.
Coarsen $Z$ separately in row $i$ to the indicator of $V_i$.
The joint law with $A_i$ is $P_{up_i,v_i}$. By
Proposition~\ref{prop:coarse} this can only decrease $K$.
Using \eqref{eq:realmatch} and Lemma~\ref{lem:or} gives
\[
 u\sum_i p_iR(up_i,v_i)\le\sum_i K(A_i:Z)
 \le uK(X:Z)+u^2/2 .
\]
For this fixed finite law all $up_i+v_i<1$ once $u$ is small
enough. Divide by $u$ and let it decrease to zero.
\end{proof}

\begin{theorem}\label{thm:sharp}
For every finite joint law $P$,
\[
 K(P)\ge cI(P),\qquad \Delta(P)\le\alpha_H I(P).
\]
The coefficient is sharp across all finite alphabets, with
\[
 \sup_{P:\,I(P)>0}\frac{\Delta(P)}{I(P)}
 =\alpha_H=\lim_{u\downarrow0}\frac{(1-2u)\Delta(P_{uu})}{u^2}.
\]
\end{theorem}
\begin{proof}
Suppose first that $P$ is represented by a uniform sample $x,y$
of size $M$. Take $n$ repetitions, put $N=nM$, and let $Q_N$
be the uniform edge law
of the joint type graph. Write $a,b,d$ for the sizes of the two
marginal classes and the joint class. Simultaneous permutation of
positions acts transitively on edges and hence on each marginal
class. In particular the atom masses on the three classes are
$1/a,1/b,1/d$. For each active row exclude exactly the columns
with no edge in that row. Summing over its neighbors gives
\[
 1-v_i=\frac{d}{ab},\qquad
 -\ln(1-v_i)=\ln a+\ln b-\ln d=I(Q_N).
\]
Unused rows may exclude nothing. Apply Lemma~\ref{lem:forbidden}
to $Q_N$. By Proposition~\ref{prop:transitive} its type price
equals the price of the type graph itself. Thus
\[
 c(\ln a+\ln b-\ln d)\le\ln a+\ln b-H_n(x,y).
\]
The limit defining $F(Q_N)$ has already been taken at fixed $N$.
Divide by $N$ and now let the repetition count tend to infinity.
The class sizes give the three entropies, and the last price per
coordinate tends to $F(P)$ by definition. Continuity gives the
claim for arbitrary $P$. Finally, $I(P_{uu})\ge u^2>0$ for
$0<u<1/2$, so Theorem~\ref{thm:alpha} supplies the reverse
inequality for the supremum.
\end{proof}

\section{Equality for individual laws}\label{sec:individual}
The maximum over edge laws can hide the difference between two
laws with the same support. For instance, in a single complete
rectangle the criterion below tests whether the two endpoints are
independent. We first separate the information shared by the endpoints
from the information left inside a component.

\begin{proposition}\label{prop:auxiliary}
Let $W$ be any finite random variable jointly distributed with $X,Z$.
Write $P_w$ for the law of $(X,Z)$ conditional on $W=w$, using
only positive weights $t_w=\Pr(W=w)$. Put
$A=I(W;Z\mid X)$ and $B=I(W;X\mid Z)$. Then
\[
 -\tfrac12\min(A,B)\le \Delta(P)-\sum_w t_w\Delta(P_w)
      \le\tfrac12(A+B).
\]
In particular,
\[
 \Delta(P)\le\alpha_H I(X;Z\mid W)+\tfrac12(A+B).
\]
\end{proposition}

\begin{proof}
For a functional $L$ write $[L]=L(P)-\sum_w t_w L(P_w)$.
The difference for an entropy is mutual information with $W$.
By Proposition~\ref{prop:channel},
$[F]\ge [S(X)]+[S(Z)]/2$. Subtract $[D]$ to obtain
$[\Delta]\ge-A/2$, and use the opposite orientation for $-B/2$.

For the other direction, $\tfrac32 S(X,Z)-F$ is concave.
Indeed, in the concatenation argument of
Proposition~\ref{prop:channel}, restrict the permutation group of
the pooled sample to permutations within its two blocks.
Lemma~\ref{lem:reverse} bounds the difference of the two prices
by $3/2$ times the difference of the logarithmic joint class sizes.
The restricted price is the sum of the block prices and the restricted
joint class size is the product of the block sizes. Repeat the blocks
and divide by the total length to obtain the concavity inequality at
the empirical proportions. Repetition and approximation give all
mixtures as before. Thus $[F]\le\tfrac32[S(X,Z)]$. Subtracting
$[D]$ gives $(A+B)/2$ as the upper bound. Apply
Theorem~\ref{thm:sharp} to each $P_w$ for the last assertion.
\end{proof}

The three quantities $A,B,I(X;Z\mid W)$ are the coordinates of
tension in \cite[Definitions~2.1--2.2]{PP}. When $W$ is a common
function of the two endpoints, the first two coordinates vanish.
The component index $C$ is the common part in the sense of
G\'acs and K\"orner. Every common function is constant along
chains of incident positive cells, hence factors through $C$.
Conditional independence given $C$ is the condition of perfect
resolvability in \cite{PP}.

\begin{theorem}\label{thm:individual}
Let $P$ be any finite joint law and $C$ its support component index.
For every price as in Theorem~\ref{thm:classification},
\[
 \Delta(P)=\sum_c \Pr(C=c)\Delta(P_c)
      \le \alpha_H\big(I(X;Z)-S(C)\big),
\]
and $\alpha_H$ is optimal even for laws on two bits. Moreover
\[
 \Delta(P)=0\quad\Longleftrightarrow\quad
 X\perp Z\mid C\quad\Longleftrightarrow\quad I(X;Z)=S(C).
\]
If conditional independence fails there is an $\eps_P>0$ such
that $\Delta(P)>\eps_P$ for every such price.
\end{theorem}

\begin{proof}
Take $W=C$ in Proposition~\ref{prop:auxiliary}. Since $C$ is
determined by each endpoint, $I(X;Z\mid C)=I(X;Z)-S(C)$.
This gives the bound and the sum formula. It also gives equality
of $I(X;Z)$ and $S(C)$ under conditional independence, and this
equality forces $\Delta(P)=0$. The path laws $P_{uu}$ with
$0<u<1/2$ have constant $C$, so Theorem~\ref{thm:sharp} gives
optimality.

Suppose conditional independence fails. Then there are two rows
and two columns whose original masses have the form
\[
 \begin{pmatrix}a&b\\c&d\end{pmatrix},\qquad
 a,b,c>0,\qquad 0\le\theta=\frac{ad}{bc}<1 .
\]
Indeed, in the absence of such a minor, any two rows sharing
a positive column have coincident supports, since a missing fourth
corner would give $d=0$. Their entries are proportional, since any
unequal cross products could be ordered as above. Along a chain
all normalized rows therefore agree, giving a product law in each
component.

Set $w=abc/(\max(a,b)\max(a,c))$ and let $Q_t$ have entries
$(1,1,1,t)/(3+t)$ in row order. For every positive integer $n$,
\begin{equation}\label{eq:minor}
 n\Delta(P)\ge (3+\theta^n) w^n\Delta(Q_{\theta^n}).
\end{equation}
To see this, take $n$ independent copies. Retain only the two
constant words on each side. Accept them on the row side with
probabilities $(c/\max(a,c))^n,(a/\max(a,c))^n$, respectively.
On the column side use $(b/\max(a,b))^n,(a/\max(a,b))^n$.
Use independent random choices for the two tests.
The surviving masses are $w^n(1,1,1,\theta^n)$.
Apply Proposition~\ref{prop:channel} successively, retaining the
successful branches, and use Theorem~\ref{thm:join} on the input.

Now $Q_{\theta^n}\to U_3$. The edit bound \eqref{eq:edit} for $F$
is independent of the price, and $D$ is continuous. The uniform
positive bound on $\Delta(U_3)$ from Section~\ref{sec:joint} thus
gives, for a single sufficiently large $n$, a common positive lower
bound on $\Delta(Q_{\theta^n})$. Equation~\eqref{eq:minor} finishes
the proof.
\end{proof}

\section{A limit on even cycles}\label{sec:cycles}
We now replace the large circulant in the positivity argument by
an explicit graph. For $m\ge2$ let $B_m$ have edges $(x,x)$ and
$(x,x+1)$ for $x\in C_m$. It is a cycle on $2m$ vertices.
Translations and $(x,y)\mapsto(-x,1-y)$ act transitively on the
edges. The uniform law $U_{B_m}$ has uniform marginals, so by
Proposition~\ref{prop:transitive}, in natural units,
\[
 g_m:=\Delta(U_{B_m})=H(\T_{B_m})-\tfrac32\ln m-\tfrac12\ln 2,
 \qquad I(U_{B_m})=\ln m-\ln 2.
\]

\begin{theorem}\label{thm:cycles}
For each fixed price the sequence $g_m$ has a limit $\gamma_H$ and
\[
 |g_m-\gamma_H|\le e_m:=\tfrac32\ln\frac{2m}{2m-1}.
\]
For every nonzero $X\in\C^{2\times d}$,
\[
 \gamma_H\ge(\ln 2)\big(h(X)-\lb d-\tfrac12\big).
\]
In particular $\gamma_H>0.00282625\ln2$.
\end{theorem}
The error estimate is uniform in the price. We first prove
convergence by opening a cycle at one edge.
To compare with a list, we apply the Fourier construction to many
cycles together, paying for the doubling of the modulus only once.

\begin{proof}[The limit]
Let $G$ have $M$ edges and admit an edge-transitive action preserving
both sides. For any nonempty set $S$ of edges,
\[
 H(\T_G)\le H(\T_{G|S})+\tfrac32\ln(M/|S|).
\]
Indeed use the group of edge permutations preserving the two
endpoint partitions. Observe the endpoints of the image of a
fixed edge. Select one group element for each edge in $S$ and apply
Lemma~\ref{lem:reverse}. Repeated edge labels in the original group
description can be merged or reproduced at the edge site.

For $N\ge m$, any $2m-1$ consecutive edges of $B_N$ form the path
$L_m$ obtained by opening one edge of $B_m$. Restricting $B_N$
to this path and using $H(\T_{L_m})\le H(\T_{B_m})$ gives
$g_N\le g_m+e_m$. Conversely, split the vertices of $B_N$ in cyclic
order into $q=\lfloor N/m\rfloor$ full blocks of $2m$ vertices and
a remainder. Keep only the path in each full block. This direct sum
gives
\[
 H(\T_{B_N})\ge H(\T_{L_m})+\tfrac32\ln q
 \ge H(\T_{B_m})-e_m+\tfrac32\ln q.
\]
Thus $g_N\ge g_m-e_m-\tfrac32\ln(N/(mq))\ge g_m-e_m-3/(2q)$.
As $e_m\to0$, these inequalities give the Cauchy criterion.
Letting $N\to\infty$ at fixed $m$ gives the stated error.
\end{proof}

\begin{proof}[Comparison with lists]
Write $Z_m$ for the list with columns $(1,\chi_m(v))^\top$,
$v\in C_m$. For $n=m-1$ we first prove
\begin{equation}\label{eq:binary}
 h(Z_m)-\lb m\ge h(X)-\lb d-\frac{3d\lb m}{2(m-1)} .
\end{equation}
Choose $t\in\C$ so that $w_i=X_{1i}+tX_{2i}$ is nonzero for
every nonzero column. There are only finitely many forbidden values.
Put $\xi_i=X_{2i}/w_i$ there, and $\xi_i=0$ on zero columns.
From $(1,\xi_i)^\top$ we recover $X_i$ by subtracting $t$ times
the second row from the first and scaling column $i$ by $w_i$.
This is a local operation on the list tensor.

Only the number of occurrences of the second row in each column
now matters. For $0\le c\le m-1$ the frequencies $c\bmod m$ are
distinct, so
\[
 \xi_i^c=\sum_{v\in C_m}w'_i(v)\chi_m(vc),\qquad
 w'_i(v)=\frac1m\sum_{j=0}^{m-1}\xi_i^j\chi_m(-vj),
\]
with $\xi_i^0=1$. Multiply these expansions over the columns in
each label word. The argument of Proposition~\ref{prop:transfer}
bounds the price of the $n$th power by $\tfrac32d\lb m$ plus $n$
times the largest price of a selection from $Z_m$. Now
\eqref{eq:rotate} gives \eqref{eq:binary}. Using both row counts
without normalization would fail the injectivity hypothesis for
the shifts $0,1$.

Choose pairwise coprime integers $m_1,\ldots,m_r\ge2$ and put
$M=\prod_i m_i$. For $b\in\{0,1\}^r$ use the shifts
$s_b=\sum_i b_i M/m_i\bmod M$. The map
\[
 (x_i)_i\longmapsto \sum_i x_i M/m_i\bmod M
\]
is a bijection from $\prod_i C_{m_i}$ to $C_M$, since reduction
modulo $m_i$ multiplies the $i$th coordinate by a unit.
It sends coordinate steps $b$ to distinct shifts $s_b$.
In the doubled graph $G_s$ modulo $2M$ the parity is preserved.
Writing each vertex as $2x+\eps$ and using the bijection on $x$
identifies its tensor with two disjoint copies of
$\bigotimes_i\T_{B_{m_i}}$. On the character side the columns are
indexed by the unscaled residues of $v$, since
\[
 \chi_M(vs_b)=\prod_i\chi_{m_i}\big((v\bmod m_i)b_i\big).
\]
The list tensor is therefore the product of the list tensors of
the $Z_{m_i}$. One application of Lemma~\ref{lem:fourier} gives
\[
 \sum_i\left(h(Z_{m_i})-\lb m_i-\tfrac12-g_{m_i}/\ln2\right)
 \le\tfrac32 .
\]
If $\gamma_H$ were smaller than the claimed bound,
\eqref{eq:binary} and convergence would bound every summand below
by a fixed positive number for all sufficiently large moduli.
One can take arbitrarily many such pairwise coprime moduli,
each new one a large multiple of the preceding product plus one.
This is a contradiction. Finally use $X=Q$ and
Lemma~\ref{lem:harmonic}.
\end{proof}

\section{Effective bounds from one cycle}\label{sec:numbers}
The cycle with $4096$ vertices per side gives a numerical bound on
the coefficient. Encoding its vertices by twelve bits will then
give a lower bound at the uniform law $U_3$ itself.

\begin{corollary}\label{cor:cycle}
Every price in Theorem~\ref{thm:classification} satisfies
\[
 g_{4096}>0.00256\ln 2>0.00176,\qquad
 \alpha_H\ge\frac{g_{4096}}{11\ln2}>\frac1{4300}.
\]
\end{corollary}
\begin{proof}
Use $e_{4096}\le3/(2\cdot8191)$ and $\ln2>0.69$ in
Theorem~\ref{thm:cycles}. Now use $I(U_{B_{4096}})=11\ln 2$
in Theorem~\ref{thm:sharp}.
\end{proof}

\begin{proposition}\label{prop:cyclepath}
For every integer $k\ge2$,
\[
 g_{2^k}\le 6(k-1)\Delta(U_3).
\]
In particular $\Delta(U_3)>1/37500$.
\end{proposition}
\begin{proof}
For a nonempty tuple $V=(V_i)$ of conditionally independent observations
given $Y$, matching gives
\[
 \Delta(Y:V)\le\sum_i\Delta(Y:V_i).
\]
Indeed use \eqref{eq:realmatch} with the common site on the left,
write $K=I/2-\Delta$ and cancel the entropy terms using
$S(V\mid Y)=\sum_i S(V_i\mid Y)$. This also works with the common
site on the right. We keep the physical roles of the sites fixed
throughout the following two applications.

Let $R$ be a fair bit, and let $T$ reveal $R$ with probability
$1/2$, giving an erasure symbol otherwise. First we show
$\Delta(T:R)\le3\Delta(U_3)$. Encode $T$ by the indicators of
revealing zero and revealing one. Given $R$ one indicator is zero
and the other is a fair bit, so matching with the common right
site applies. Each indicator paired with $R$ gives, after relabelling,
the law $P_{1/4,1/2}$ of Section~\ref{sec:alpha}. Now
\[
 U_3=\tfrac23 P_{1/4,1/2}+\tfrac13 P_{1/2,0}.
\]
These two laws share the channel from right to left.
Proposition~\ref{prop:channel} and nonnegativity give the claim.

Label the $2^k$ right vertices of $B_{2^k}$ by all binary words
of length $k$ in cyclic Gray order. To construct the order start
with $0,1$, prepend zero to a copy of the current list and one
to a reversed copy, and concatenate. Within either copy consecutive
words differ in one place, and both joins change only the new bit.
For a uniform edge, write $Y$ for the left vertex and $V$ for the
word at the right vertex. Given $Y$, exactly one bit is fair and all
others are fixed. Apply matching with the common left site.

For each $i$ the conditional law of $V_i$ given $Y$ is determined by
a symbol $T_i$ that records the known value or an erasure when
the bit is fair. By Theorem~\ref{thm:refine},
$\Delta(Y:V_i)=\Delta(T_i:V_i)$. Average the latter law with the
one obtained by flipping the bit and each known symbol together.
The channel from the symbol to the bit is unchanged. Thus the
new excess is at least the old one by Proposition~\ref{prop:channel}.
The symmetrized law is a mixture of the fair bit fully revealed and
the fair bit always erased, with erasure weight
$\Pr(T_i\text{ is an erasure})$.

These weights sum to one. Add the $k$ symmetrized laws and $k-2$
copies of the always erased law, giving each of the $2(k-1)$ terms
equal weight. The mixture is the law of $(T,R)$ with the same
channel from left to right. Another application of
Proposition~\ref{prop:channel} gives
\[
 g_{2^k}\le\sum_i\Delta(Y:V_i)\le 2(k-1)\Delta(T:R).
\]
Combine the two estimates and use $k=12$ in
Corollary~\ref{cor:cycle}.
\end{proof}

For any law with $d=0$ in \eqref{eq:minor}, taking $n=1$ now
gives $\Delta(P)>w/12500$. At the maximizing law we can evaluate
the cost of the two tests from the endpoint degrees.

\begin{corollary}\label{cor:effective}
Let $G$ contain an induced three-edge path, and let $d_L,d_R$
be the maximum degrees in $G$ of the two path vertices on the
left and on the right, respectively. Then
\[
 H(\T_G)-D_G>\frac1{12500\,|E|(d_Ld_R)^{2/3}}
             \ge\frac1{12500\,|E|^{7/3}}.
\]
\end{corollary}
\begin{proof}
Write $p_i,q_j$ for the marginal masses at the maximizing law $P_*$
of Lemma~\ref{lem:optimizer}. Put $\lambda=\exp(-2D_G)$, so each
edge has mass $\lambda/(p_i q_j)$. Let $R,S$ be the largest
marginal masses on the two path vertices on each side.
On these rows and columns accept independently with probabilities
$p_i/R$ and $q_j/S$, rejecting all other vertices. Each surviving
cell has mass $\lambda/(RS)$. As in \eqref{eq:minor}, this gives
\[
 H(\T_G)-D_G\ge\Delta(P_*)\ge
  \frac{3\lambda}{RS}\Delta(U_3)>\frac{\lambda}{12500RS}.
\]
An edge of largest mass has mass at least $1/|E|$, and each
incident marginal is at least this large. Thus
$\lambda\ge |E|^{-3}$. In a row of degree $d>0$ some edge has
mass at least $p_i/d$. Its column mass is at least that edge mass,
so $\lambda\ge p_i^3/d^2$. Likewise $q_j^3\le d^2\lambda$ in a
column of degree $d$. Hence $RS\le(d_Ld_R)^{2/3}\lambda^{2/3}$,
which proves the bound and completes Theorem~\ref{thm:classification}.
\end{proof}

\section{The cost of missing pairs}\label{sec:loss}
Write $m,n$ for the sizes of the two vertex sets, including isolated
vertices. Let $\rho=1-|E|/(mn)$ be the fraction of missing pairs and
$r_i,s_j$ the missing fractions in row $i$ and column $j$. Assume
$0<\rho<1$. Define
\[
 M_X=\frac1m\sum_i r_i^2,\qquad M_Z=\frac1n\sum_j s_j^2,\qquad
 \sigma=\frac{M_X+M_Z}{\rho},\qquad
 \mathcal L(G)=\ln(mn)-H(\T_G).
\]
The mean of each list of missing fractions is $\rho$. Their
variances are $M_X-\rho^2$ and $M_Z-\rho^2$, so $\sigma\ge2\rho$.
Write $U_A$ for the uniform law on $A$ and
$\mathcal R(p)=\ln|A|-S(p)$ for the relative entropy of a law $p$ on $A$
with respect to $U_A$.

\begin{theorem}\label{thm:loss}
For each fixed price, put $c=1/2-\alpha_H$. Then
\begin{align}
 \mathcal L(G)
 &\ge -c\ln(1-\rho)+\min_{P\text{ on }E}
  \big\{(1-c)\big(\mathcal R(P_X)+\mathcal R(P_Z)\big)+c\mathcal R(P)\big\}\label{eq:lossmin}\\
 &\ge -c\ln(1-\rho)+\frac{c(1-c)}{2(2-c)(1-\rho)}\big(\rho\sigma-2\rho^2\big).
   \label{eq:lossvar}
\end{align}
In particular, if $c>0$, then along any sequence with $\rho\to0$
and $\mathcal L(G)/\rho\to c$ we have $\sigma\to0$.
\end{theorem}

\begin{proof}
Rewrite Theorem~\ref{thm:sharp} as
$F(P)\le(1-c)(S(X)+S(Z))+cS(X,Z)$. Choose a law attaining
$H(\T_G)$ in Theorem~\ref{thm:continuous}. Since each edge is
determined by its endpoints, $S(X,Z)=S(P)$. Substitution gives
\eqref{eq:lossmin}, with the minimum attained by compactness
and continuity.

For the minimum we use an exponential test. For any real
function $t$ on $A$,
\begin{equation}\label{eq:test}
 \mathcal R(p)\ge\sum_i p_it_i-\sum_i U_A(i)(e^{t_i}-1).
\end{equation}
Indeed, $a\ln(a/b)\ge a(1+t)-be^t$ for $a\ge0,b>0$ by the tangent
inequality at $be^t$, with zero terms taken by continuity. Sum
with $a=p_i,b=U_A(i)$. At $t=0$ this also gives nonnegativity.

We need the remainder bound
\[
 s(e^t-1-t)\le t^2/2\qquad(0\le s\le1,\ s\le1-t).
\]
The derivative of the difference at $u$ is $s(e^u-1)-u$.
It is nonnegative for $u\le0$ by $e^u\ge1+u$. For $0\le u\le t$
it is nonpositive by $s\le1-u$ and $(1-u)e^u\le1$.

Put $u_i=1/m$, $v_i=(U_E)_X(i)$, $z_i=r_i-\rho$ and
$\beta=c/(2-c)$. Then $v_i(1-\rho)=u_i(1-r_i)$.
Apply \eqref{eq:test} to $P_X$ with $t_i=-\beta z_i$ and to $P$
with $t=(1-\beta)z_i$ on each edge of row $i$. Combine with
weights $1-\beta,\beta$. The terms involving $P$ cancel.
Multiply by $1-\rho$ and apply the remainder bound with $s=1-\rho$
and $s=1-r_i$, respectively. The conditions on $s$ follow from
$0\le\beta\le1$ and $0\le r_i,\rho\le1$. This gives
\begin{align*}
 &(1-\rho)\big((1-\beta)\mathcal R(P_X)+\beta\mathcal R(P)\big)\\
 &\quad\ge \sum_i u_i\left(\beta(1-\beta) z_i^2
 -\tfrac12\big((1-\beta)\beta^2+\beta(1-\beta)^2\big)z_i^2\right)
 =\tfrac12\beta(1-\beta)(M_X-\rho^2).
\end{align*}
Use the same argument for columns. Multiply the sum of the two
estimates by $(2-c)/(2(1-\rho))$ to obtain \eqref{eq:lossvar}.
Since $(1-c)/(2(2-c)(1-\rho))\ge1/6$ and $-\ln(1-\rho)\ge\rho$,
\[
 c+\frac c6(\sigma-2\rho)\le\frac{\mathcal L(G)}{\rho}.
\]
When $c>0$ this implies the stated necessity.
\end{proof}

\begin{proposition}\label{prop:uniformloss}
The uniform edge law gives the complementary estimate
\[
 \frac{\mathcal L(G)}{\rho}\le
 \frac1{2(1-\rho)}+\frac{\sigma}{2(1-\rho)^2}
 -\frac{\Delta(U_E)}{\rho}.
\]
\end{proposition}
\begin{proof}
For $u=U_A$, applying $\ln a\le a-1$ on the positive support yields
$\mathcal R(p)\le\sum_i(p_i-u_i)^2/u_i$. With $p=(U_E)_X$
this last sum is $(M_X-\rho^2)/(1-\rho)^2$ by the formula for
$v_i$ above. Use the analogous column bound as well.
By $H(\T_G)\ge F(U_E)=D(U_E)+\Delta(U_E)$,
\[
 \mathcal L(G)\le-\tfrac12\ln(1-\rho)
 +\frac{\rho\sigma}{2(1-\rho)^2}-\Delta(U_E).
\]
Use $-\ln(1-\rho)\le\rho/(1-\rho)$ and divide by $\rho$.
\end{proof}

\section{Sampling both sides with replacement}\label{sec:sampling}
The same three-edge constant controls the loss when missing
pairs are spread out. We can test this using a square of fixed
size, whether or not the original graph is close to square.

\begin{theorem}\label{thm:near}
Fix the price. For every sequence of nonempty finite simple
bipartite graphs with $0<\rho<1$,
\[
 \sigma\to0 \quad\Longrightarrow\quad
 \frac{\ln(mn)-H(\T_G)}{\rho}\longrightarrow c.
\]
There is no condition on $m/n$. If $c>0$ and $\rho\to0$, the
converse holds as well.
\end{theorem}

We prove a finite estimate and then choose the sample size.
For $\ell\ge2$, put $u_\ell=1/(\ell+1)$ and
\[
 A_\ell=(\ell^2-1)\Delta(P_{u_\ell,u_\ell}).
\]
Since $\ell^2-1=(1-2u_\ell)/u_\ell^2$, Theorem~\ref{thm:alpha}
gives $A_\ell\to\alpha_H$.

\begin{proposition}\label{prop:sample}
For every such graph and integer $\ell\ge2$,
\[
 \frac{\Delta(U_E)}{\rho}\ge
 \frac{A_\ell}{1-\rho}\max\{0,1-(\ell-1)\sigma-(\ell-1)^2\rho\}
 \ge A_\ell(1-\ell^2\sigma).
\]
\end{proposition}

\begin{proof}
For nonnegative weights $w$ on the edges let $|w|$ be their
sum and put $\mathcal B(w)=|w|\Delta(w/|w|)$, setting $\mathcal B(0)=0$.
If $k$ is a random nonnegative function on the rows taking finitely
many possible values, with $\mathbb E k(i)=a>0$ for every $i$,
then
\begin{equation}\label{eq:weighted}
 \mathbb E \mathcal B(k w)\le a\mathcal B(w),\qquad (kw)(i,j)=k(i)w(i,j).
\end{equation}
For $|w|>0$ mix the laws $kw/|kw|$ with weights
$\Pr(k)|kw|/(a|w|)$, discarding zero terms. The mixture is
$w/|w|$ and each conditional column law given a row of positive
mass is unchanged. Apply Proposition~\ref{prop:channel}.
The case $w=0$ is immediate. The same argument works on columns.

Independently draw $\ell$ rows and $\ell$ columns, each draw uniform
with replacement. Write $N_i,M_j$ for their multiplicities and
$W(i,j)=N_iM_j$ on edges. Their respective means are $\ell/m$
and $\ell/n$. Starting with unit edge weights, apply
\eqref{eq:weighted} to columns at fixed sampled rows and then to
rows. This gives
\[
 \mathbb E \mathcal B(W)\le \ell^2(1-\rho)\Delta(U_E).
\]

Suppose the sample has just one missing position $(a,b)$.
The uniform law on the $\ell^2-1$ occupied positions pushes forward
to $W/|W|$. The row label at $a$ must
occur just once, since a duplicate would give another missing pair
in column $b$. The same holds for the column label at $b$. The
conditional column position is uniform off $b$ in row $a$ and
uniform on all columns otherwise. The analogous statement holds
for row positions.
\par
By Theorem~\ref{thm:refine}, we can replace either position by its
label or the indicator of its special index without changing $\Delta$.
The replacement pushes forward the opposite conditional law, so we can repeat the step.
Thus the sampled labels and the two indicators in Figure~\ref{fig:square}
give the same $\Delta$. As $|W|=\ell^2-1$, we obtain
$\mathcal B(W)=(\ell^2-1)\Delta(P_{u_\ell,u_\ell})=A_\ell$.

\begin{figure}[htbp]
\centering
\begin{tikzpicture}[x=0.54cm,y=0.54cm,font=\small,>=Stealth]
\foreach \i in {0,...,5}{
  \draw[thin] (\i,0)--(\i,5) (0,\i)--(5,\i);
}
\draw[very thick] (4.17,4.17)--(4.83,4.83) (4.17,4.83)--(4.83,4.17);
\node at (-.55,4.5) {$a$};
\node at (4.5,5.55) {$b$};
\draw[->] (5.7,2.5)--node[above] {group} node[below] {positions} (10,2.5);
\draw (11,0) rectangle (19,5);
\draw (11,3)--(19,3) (16,0)--(16,5);
\node at (13.5,1.5) {$(\ell-1)^2$};
\node at (13.5,4) {$\ell-1$};
\node at (17.5,1.5) {$\ell-1$};
\node at (17.5,4) {$0$};
\node at (10.5,4) {$1$};
\node at (10.5,1.5) {$0$};
\node at (13.5,5.55) {$0$};
\node at (17.5,5.55) {$1$};
\end{tikzpicture}
\caption{A sample with one missing position, illustrated at
$\ell=5$ with the special indices moved to the top and right.
The arrow groups by the indicators of row $a$ and column $b$.
Divide the counts by $\ell^2-1$ to obtain $P_{u_\ell,u_\ell}$.}
\label{fig:square}
\end{figure}

Write $Y_z$ for the indicator that position $z$ is missing.
For each $z$ there are $\ell-1$ other positions in its row,
$\ell-1$ in its column and $(\ell-1)^2$ in neither. In the first
case the two column draws are independent given the sampled row,
giving $\mathbb E Y_zY_w=M_X$. In the second case this expectation
is $M_Z$, and in the last case it is $\rho^2$ by independence of
all four draws. Repeated labels need no exception.
Consequently
\[
 \mathbb E\sum_z\Big(Y_z-\sum_{w\ne z}Y_zY_w\Big)
  =\ell^2\rho\big(1-(\ell-1)\sigma-(\ell-1)^2\rho\big).
\]
The sum equals one when exactly one position is missing and is nonpositive
otherwise. Multiply the positive part of its expectation by
$A_\ell$ to get a lower bound on $\mathbb E\mathcal B(W)$.
Dividing by $\ell^2\rho(1-\rho)$ gives the first bound. The second
follows from $\rho\le\sigma/2$ and nonnegativity.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:near}]
Since $2\rho\le\sigma$, the forward hypothesis implies $\rho\to0$.
For every fixed $\ell\ge2$, the two preceding propositions and
Theorem~\ref{thm:loss} give
\[
 c\le\frac{\mathcal L(G)}{\rho}
 \le\frac1{2(1-\rho)}+\frac{\sigma}{2(1-\rho)^2}
      -A_\ell(1-\ell^2\sigma).
\]
The right side tends to $1/2-A_\ell$. Given any upper target
strictly above $c$, first choose $\ell$ so this limit lies below
the target, then take the graphs sufficiently far along the
sequence. The converse was proved in Theorem~\ref{thm:loss}.
We leave open whether $c$ is positive for every price.
\end{proof}

\section{Two patterns of missing pairs}\label{sec:examples}
Keep the price fixed. The following limits distinguish a dispersed
pattern from one concentrated on a single row.

\begin{corollary}\label{cor:diagonal}
For $q\ge2$, let $J_q$ be the bipartite graph on two copies of
$\{1,\ldots,q\}$ with edges $(i,j)$ for $i\ne j$. Then
\[
 \lim_{q\to\infty}(q-1)
 \left(H(\T_{J_q})-\tfrac12\ln(q^3(q-1))\right)=\alpha_H .
\]
\end{corollary}
\begin{proof}
Here each row and column is missing one pair. Hence $\rho=1/q$
and $\sigma=2/q$. The expression under the limit is
\[
 (1-\rho)\left(\frac{-\ln(1-\rho)}{2\rho}
                       -\frac{\mathcal L(J_q)}{\rho}\right).
\]
Use $\rho\le-\ln(1-\rho)\le\rho/(1-\rho)$
and Theorem~\ref{thm:near}.
\end{proof}

\begin{proposition}\label{prop:row}
Let $G_q$ have $q$ rows and $q$ columns, $q\ge2$.
Keep all pairs in the first $q-1$ rows, and just one in the last.
Then $\rho\to0$ and $\mathcal L(G_q)/\rho\to 1$.
\end{proposition}
\begin{proof}
Write $M=q(q-1)$, so $\rho=(1-1/q)/q$. The complete rectangle
of size $M$ alone has price $\ln M$ by
Theorem~\ref{thm:classification}, and is a restriction of the graph.
For an upper bound decompose the tensor into this rectangle and
the single edge. Subadditivity of the evaluation gives
\[
 0\le H(\T_{G_q})-\ln M\le\tfrac32\ln(1+M^{-2/3})
 \le\tfrac32 M^{-2/3}.
\]
Since $M\ge(q/2)^2$, multiplying the last bound by $q$ gives
at most $3(q/2)^{-1/3}$. Now
\[
 \frac{\mathcal L(G_q)}{\rho}=
 \frac{-q\ln(1-1/q)-q(H(\T_{G_q})-\ln M)}{1-1/q}
 \longrightarrow 1.\qedhere
\]
\end{proof}

\paragraph{What remains open.}
The coefficient controlling the loss of a dispersed missing pair is
fixed by a three-edge limit. Our lower bound on $\alpha_H$ uses
one cycle and need not be optimal. It remains open whether every
planar price satisfies $\alpha_H<1/2$, or whether different prices give
different values of $\alpha_H$.

\paragraph{Formal proofs and scope.}\label{sec:formal}
The Lean proofs accompany this paper in
\url{https://github.com/ixixi/atg-papers}.
In the same revision, \texttt{FORMALIZATION.md} indexes the
declarations in \texttt{ATG/Graphs} by paper label.
The proof for a given evaluation starts from the local rules
and \eqref{eq:walsh} in \texttt{Rules.lean}.
The theorem \texttt{system\_of\_planar} also derives these inputs
from the earlier hypotheses \texttt{ATG.A.Planar} (including the
Gaussian cut formula) and the multiplicative local rules in both
orders with the edge in the middle.

The full check in \texttt{checks/Graphs/verify.py} uses Lean 4.35.0.
It includes the existence proof of \cite{OAILean} and the direct
rectangle argument of \cite{A}. In the namespace \texttt{ATG.Graphs},
\texttt{placed\_results} applies the results to every compatible
system and every ordered unit equilateral triangle.
The theorem \texttt{simultaneous\_results} obtains one such pair
for the graph classification, the bounds for individual laws,
the numerical estimates and the asymptotics for missing pairs
together. For the pinned dependencies and verification instructions
see \texttt{checks/Graphs}.

For the individual arguments, the following declarations are in
the same namespace.
\begin{center}\small
\begin{tabular}{@{}ll@{}}
\toprule
Graph classification and gap & \texttt{graph\_classification}, \texttt{graph\_number}\\
Information bounds & \texttt{universal\_coefficient}, \texttt{support\_equality}, \texttt{residual\_sharp}\\
Cycles and constants & \texttt{cycle\_limit}, \texttt{binary\_nonzero}, \texttt{alpha\_number}\\
Missing pairs & \texttt{loss\_spread}, \texttt{sample\_refined}, \texttt{first\_order}, \texttt{first\_order\_iff}\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{AI assistance.}
AI systems contributed mathematical arguments, drafting, Lean
formalization and checks, including feedback on earlier versions.

\end{document}